\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.2cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Mixed norms and logarithmic endpoints for fractional Schrödinger maximal operators},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Mathematics},
  pdfkeywords={Fractional Schrödinger, maximal operators, mixed norms, logarithmic endpoints}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Fractional Schrödinger maximal operators]{Mixed norms and logarithmic endpoints for fractional Schrödinger maximal operators}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf1}

\begin{document}
\begin{abstract}
We determine mixed input--output maximal bounds for fractional Schr\"odinger means on the line, including strong type with Lorentz output on the crossing \(2<p<3,\ q=2p'\), and exact logarithmic refinements in the stated ranges. We construct real quantitative divergence examples and establish critical-constant blow-up and short-time norm orders; the positive first-logarithm weak endpoints at \((1,1)\) for \(0<\gamma\le1\) and \((3,3)\) remain unresolved here.
\end{abstract}
\maketitle
\section{Statements and the known diagonal baseline}
Throughout $0<\alpha<1$ and
\[
 U_tf(x)=\frac1{2\pi}\int e^{i(x\xi+t|\xi|^\alpha)}\widehat f(\xi)\,d\xi,
 \qquad \mathcal Mf=\sup_{|t|\le1}|U_tf|.
\]
We use $\widehat f(\xi)=\int e^{-ix\xi}f(x)\,dx$ and $\langle\xi\rangle=(1+|\xi|^2)^{1/2}$. Put $J=(1+D_x^2)^{1/2}$, $D_x=-i\partial_x$,
$L(\xi)=\log(e+\langle\xi\rangle)$,
$L_2=\log(e+L)$, $L_3=\log(e+L_2)$, and
$X_{s,\gamma}^p=J^{-s}L(D_x)^{-\gamma}L^p$ with its natural norm.
For classical context on Schr\"odinger convergence, see Carleson~\cite{Carleson} and Dahlberg--Kenig~\cite{DK}; for standard multiplier and oscillatory-integral tools see Stein~\cite{Stein}. The initial maximal estimates are on Schwartz functions; local means
output restricted to any fixed nonempty bounded open interval.

Chen, Fan, Jiang, Liu and Zheng \cite[Theorems 1.1--1.2]{CFJLZ}
proved the following pure-power diagonal classification. The
almost-everywhere convergence threshold is $s>\alpha/2$ at $p=1$,
$s\ge\alpha/(2p)$ for $1<p<3$, and $s>\alpha/6$ for $3\le p\le\infty$.
The global strong $p\to p$ maximal estimate has the same conditions
for $p\le3$, has $s\ge\alpha(1/2-1/p)$ for $3<p<\infty$, and has
$s>\alpha/2$ for $p=\infty$. Local weak diagonal estimates have
exactly these latter ranges. These results, and the earlier quadratic
endpoint work of Chen, Fan and Liu \cite{CFL}, are prior results,
not new assertions of this paper. We use the diagonal theorem as an
input where indicated and isolate the broad estimate of \cite[Proposition 2.2]{CFJLZ} as the external interface \eqref{eq:broad} in Section~3. The mixed arguments use that explicit interface; the diagonal theorem remains a separate input where needed.
Our new arguments concern the mixed edge, logarithmic refinements,
quantitative divergence and norm asymptotics.

The diagonal pure-power classification, including local weak-type success and failure and the almost-everywhere convergence threshold, is already given in \cite[Theorems~1.1--1.2]{CFJLZ} (22 December 2026). We do not reattribute those results. Theorem~\ref{thm:mixed} extends the classification to unequal input and output exponents and identifies the affine boundaries associated with zero time, a moving packet and focusing. The nontrivial internal crossing \(2<p<3,\ q=2p'\) has the stronger output \(L^{q,p}\), obtained by summation over the distribution of a common selected time rather than separate annular bounds. Theorem~\ref{thm:logs} identifies exact logarithmic thresholds in the specified mixed and diagonal ranges; upper and lower statements at \(p=q=1\) and \(p=q=3\) are kept separate where not matched. Theorem~\ref{thm:divergence} gives real rational-time divergence with the stated iterated logarithmic weights and quantitative truncated lower rates. The short-time norm results in Theorem~\ref{thm:rates} provide a further refinement in their strong-type ranges. Some annular estimates depend on the broad input in \cite[Proposition 2.2]{CFJLZ}; it is an explicit external analytic premise, not independently replaced here.

For $u=1/p$, $v=1/q$ set
\[
 D=u-v,\quad P=(1-\alpha/2)u-(1-\alpha)v,\quad
 F=\alpha/2+(1-\alpha)u-v,\qquad s_* =\max(D,P,F).
\]
\begin{theorem}\label{thm:mixed}
Let $1\le p\le q\le\infty$. If $s>s_*$, then
$\mathcal M:X_{s,0}^p\to L^q$ is globally strong type; if $s<s_*$,
it fails even locally in weak type. At equality:
\begin{enumerate}
\item for $1<p\le q<\infty$, except $(p,q)=(3,3)$, it is globally
strong type;
\item for $p=1$ and $1<q<\infty$, it is globally weak type but fails
locally in strong type;
\item at $(1,1)$, $(3,3)$, and all points with $q=\infty$, it fails
locally in weak type.
\end{enumerate}
On the boundary $2<p<3$, $q=2p'$, the strong conclusion improves to
$L^{q,p}$. This crossing meets the quadratic endpoint $(p,q)=(2,4)$ geometrically; the theorem states strong $L^4$ at that endpoint. We do not use a limiting argument in $p$ to infer an endpoint Lorentz estimate. If $q<p$, there is no global weak estimate at any $s$.
When $q<p$, the local strong and weak estimates have the same range: for $q>3$
it is $s\ge\alpha(1/2-1/q)$, while for $q\le3$ it is the
almost-everywhere convergence range of the input exponent $p$
stated above.
\end{theorem}
\begin{theorem}\label{thm:logs}
At $s=s_*$ and $p\le q$, the exact logarithmic conditions are:
\begin{enumerate}
\item for $1<p\le q<\infty$, $(p,q)\ne(3,3)$, strong and weak type
both hold exactly when $\gamma\ge0$;
\item for $p=1$, $1<q<\infty$, strong type holds exactly when
$\gamma>1/q$, and weak type exactly when $\gamma\ge0$;
\item for $1<p\le\infty$, $q=\infty$, boundedness holds exactly
when $\gamma>1/p'$; at $(1,\infty)$ the condition is $\gamma>1$;
\item at $(1,1)$, strong type holds exactly when $\gamma>1$;
weak type fails for $\gamma\le0$ and holds for $\gamma>1$.
\end{enumerate}
At $(3,3)$, weak type fails for $\gamma\le0$. The positive-logarithm
range there, and weak type at $(1,1)$ for $0<\gamma\le1$, are not
settled here. If $q<p$ and $q>3$, at its local critical order both
local types hold exactly when $\gamma\ge0$. Strict power inequalities
are unchanged by any fixed logarithmic factor.
\end{theorem}
For $3<p<\infty$, the critical maximal order
$\alpha(1/2-1/p)$ lies strictly above the pointwise threshold
$\alpha/6$. Thus any negative power of $L$ destroys local weak
boundedness there although almost-everywhere convergence still holds.
At $p=\infty$, the analogous statement holds at $s=\alpha/2$,
with local boundedness requiring $\gamma>1$.

\begin{theorem}\label{thm:divergence}
At $s=\alpha/2$ and $p=1$, let $W=L_2^\gamma L_3^\kappa$ be eventually
nondecreasing, at least one, and $W=o(L_2)$. There is a real $f\in L^2$
with $J^sW(D)f\in L^1$ such that
$\limsup_{t\downarrow0,\ t\in\Q}|U_tf(x)|=\infty$ almost everywhere.
At $s=\alpha/6$, the same conclusion holds with
$J^sW(D)f\in L^2\cap L^\infty$ whenever
\[
 W=L_2^\gamma L_3^\kappa\ge1\text{ is eventually nondecreasing},
 \qquad \sum_{j\ge2}j^{-2\gamma}(\log j)^{-2\kappa}=\infty.
\]
In particular $W=L_2^{1/2}L_3^{1/2}$ is allowed.
Without weights, the local weak constants truncated at frequency $M$
are at least $c\log\log M$ at the first endpoint and
$c\sqrt{\log\log M}$ at the cubic endpoint, for fixed small positive
time intervals. No matching upper growth assertion is made.
\end{theorem}
The quantitative frequency selection, rather than an unspecified
``sufficiently large'' choice at each step, is required for these
iterated logarithms. The construction is given in
Section~\ref{sec:divergence}.

\section{Oscillatory kernels and logarithmic endpoints}\label{sec:kernels}
Let $K_t^{s,W}$ be the convolution kernel of $U_tJ^{-s}W(D)^{-1}$,
where $W$ is a fixed product of real powers of $L,L_2,L_3$.
We record both uniform bounds and asymptotics with their normalizations.
\begin{lemma}\label{lem:kernels}
For $0<s<1$ and $0<r=|x|\le1/2$,
\begin{equation}\label{eq:kernelbound}
 \sup_{|t|\le1}|K_t^{s,W}(x)|\lesssim
 r^{-\kappa(s)}W(1/r)^{-1},\qquad
 \kappa(s)=\max\left(1-s,\frac{1-s-\alpha/2}{1-\alpha}\right).
\end{equation}
Away from zero there is a common bounded integrable envelope. The
bound is uniform under smooth low-frequency truncation. Moreover, as $r=|x|\downarrow0$,
\begin{equation}\label{eq:bessel}
 K_0^{s,W}(x)\sim
 \frac{\Gamma(1-s)\sin(\pi s/2)}{\pi}
 \frac{r^{s-1}}{W(1/r)}.
\end{equation}
As $r\downarrow0$, for $0<s\le1/2$, fixed $t>0$, and
$N_*=(\alpha t/r)^{1/(1-\alpha)}$, $\Lambda=tN_*^\alpha$,
\begin{equation}\label{eq:stationary}
 K_t^{s,W}(x)=
 \frac{e^{-i\pi/4+i(1-\alpha)\Lambda}}
      {\sqrt{2\pi\alpha(1-\alpha)t}}
 \frac{N_*^{1-s-\alpha/2}}{W(N_*)}(1+o(1)).
\end{equation}
The latter error is uniform for $t$ in compact subintervals of
$(0,1]$ and for the displayed parameters in compact admissible ranges.
\end{lemma}
\begin{proof}
On a smooth annulus $|\xi|\asymp N$, nonstationarity, when $Nr$ and
$|t|N^\alpha$ are not comparable, gives by repeated integration by
parts
$C_MN^{1-s}W(N)^{-1}(1+Nr+|t|N^\alpha)^{-M}$.
If both are bounded the direct bound is $CN^{1-s}/W(N)$.
Summing these regions gives $Cr^{s-1}/W(1/r)$. For fixed $r,t$ only
boundedly many remaining annuli have $Nr\asymp|t|N^\alpha\gtrsim1$.
They lie between $c/r$ and $Cr^{-1/(1-\alpha)}$, and
$W(N)\asymp W(1/r)$ there. The second derivative test gives
$CN^{1/2-s}r^{-1/2}/W(N)$. Taking the appropriate endpoint according
to the sign of $1/2-s$ proves \eqref{eq:kernelbound}.
At large spatial distances the high frequencies are nonstationary.
For low frequencies subtract the nonoscillatory smooth part; on
$N\le1$ the remaining kernel is bounded by
$C_MN^{1+\alpha}(1+N|x|)^{-M}$. Its sum decays as
$(1+|x|)^{-1-\alpha}$, proving the envelope assertion.

For \eqref{eq:bessel}, set $\eta=r\xi$ and multiply the integral by
$r^{1-s}W(1/r)$. On a compact annulus the amplitude converges to
$|\eta|^{-s}$. The slow-variation bound
\[
 W(u)/W(v)\lesssim_\epsilon
 \max\{(u/v)^\epsilon,(v/u)^\epsilon\}\quad(u,v\ge1)
\]
allows passage near zero with $\epsilon<1-s$; integration by parts
on large dyadic annuli controls the tail. The remaining cosine
integral gives the stated Gamma factor.
For \eqref{eq:stationary}, set $\xi=N_*\eta$.
The phase is $\Lambda(\alpha\operatorname{sgn}(x)\eta+|\eta|^\alpha)$.
Its unique stationary point is $-\operatorname{sgn}(x)$, with
second derivative $-\alpha(1-\alpha)$ and phase value $1-\alpha$.
In a fixed neighborhood the amplitude, after extraction of
$N_*^{-s}/W(N_*)$, has uniformly bounded derivatives and value
$1+O(N_*^{-2})$ at the point. The prefactor from stationary phase and the Jacobian is $(2\pi)^{-1}N_*\sqrt{2\pi/(\Lambda\alpha(1-\alpha))}$, giving the stated coefficient after substituting $\Lambda=tN_*^\alpha$. Stationary phase has relative error $O(\Lambda^{-1})$. Outside, dyadic integration by parts gives a
bounded remainder for $t\ge t_0>0$, which is smaller than the stated
main term. These estimates also prove the uniformity assertions.
\end{proof}

At $p=1$, $1<q<\infty$, the critical order has $\kappa(s_*)=1/q$.
The envelope $r^{-1/q}(\log(1/r))^{-\gamma}$ belongs to weak $L^q$
exactly for $\gamma\ge0$, and to strong $L^q$ exactly for
$\gamma>1/q$. Convolution proves sufficiency. Smooth approximate
identities and Fatou prove necessity from \eqref{eq:bessel} if
$q\ge2$ and from \eqref{eq:stationary} if $q<2$.
At $q=1$ the same integral gives strong type exactly for $\gamma>1$;
it does not by itself decide weak type.
For $q=\infty$, $1<p\le\infty$, the critical exponent has
$\kappa(s_*)=1/p'$. The envelope is in $L^{p'}$ exactly for
$\gamma>1/p'$, proving the upper bound. At one fixed interior spatial
point use duality, with \eqref{eq:bessel} when $p\le2$ and
\eqref{eq:stationary} when $p>2$, to obtain necessity. Smooth data
make the output continuous, so a point value is bounded by its
essential supremum. For $p=\infty$, approximate the conjugate phase
of the kernel on compact annuli by smooth bounded functions before
expanding the annuli. At $(1,\infty)$, $s_*=1$ and the integral
$\int_2^M(\xi W(\xi))^{-1}d\xi$ at $t=x=0$ gives exactly the
condition $\gamma>1$; the input may be taken as a positive smooth
low-pass approximate identity with bounded $L^1$ norm.

\begin{proposition}\label{prop:blowup}
Let $C_p(s,\gamma)$ be the complex-input global strong $p\to p$
norm of $\mathcal MJ^{-s}L(D)^{-\gamma}$, for $p=1,\infty$.
Then, also for output restricted to any fixed nonempty bounded open
interval,
\[
 \lim_{\epsilon\downarrow0}\epsilon C_p(\alpha/2+\epsilon,0)
 =\lim_{\epsilon\downarrow0}\epsilon C_p(\alpha/2,1+\epsilon)
 =\sqrt{2\alpha(1-\alpha)/\pi}.
\]
\end{proposition}
\begin{proof}
An upper bound is the integral of the pointwise time envelope of the
kernel. A lower bound is the absolute integral near zero at $t=1$,
using approximate identities for $p=1$ and duality for $p=\infty$.
Put $c_\alpha=\sqrt{\alpha/(2\pi(1-\alpha))}$.
For $t_0\le t\le1$, \eqref{eq:stationary} has modulus asymptotic to
\[
 c_\alpha\frac{\sqrt t}{r}
 \frac{N_*^{-(s-\alpha/2)}}{L(N_*)^\gamma}.
\]
In the first limit, $\sqrt t\,t^{-\epsilon/(1-\alpha)}\le1$
for small $\epsilon$, and the one-sided radial integral is
asymptotic to $(1-\alpha)/\epsilon$. In the second,
$L(N_*)\sim\log(1/r)/(1-\alpha)$ uniformly, giving the same leading
factor. Both leading envelopes are attained at $t=1$.
The error is uniform after first restricting $r<r_0$, and away from
zero the envelope is uniformly integrable.

For $0<|t|<t_0$, the low-oscillation and nonstationary terms are
bounded by $Cr^{\alpha/2-1}$. The stationary annuli have $N\asymp N_*\gtrsim1/r$. The second derivative bound gives
\[ C|t|^{-1/2}N_*^{1-s-\alpha/2}L(N_*)^{-\gamma}. \]
At $s=\alpha/2+\epsilon$ and $\gamma=0$ this is
\[ C|t|^{1/2-\epsilon/(1-\alpha)}r^{-1+\epsilon/(1-\alpha)}\le Ct_0^{1/4}r^{-1+\epsilon/(1-\alpha)} \]
for $0<\epsilon<(1-\alpha)/4$. At $s=\alpha/2$ and $\gamma=1+\epsilon$, use $L(N_*)\gtrsim L(1/r)$ to get $Ct_0^{1/2}r^{-1}L(1/r)^{-1-\epsilon}$, plus the preceding integrable term. Multiply by $\epsilon$ and then let $t_0\downarrow0$.
The two sides of the origin contribute
$2c_\alpha(1-\alpha)=\sqrt{2\alpha(1-\alpha)/\pi}$.
\end{proof}

\section{Single-annulus estimates at the mixed boundary}\label{sec:annulus}
We give the analytic input for the new edge rather than assuming
summability of uniform annular estimates. Write
\[
 Vg(x,t)=\frac1{2\pi}\int e^{i(x\xi+t\phi(\xi))}\widehat g(\xi)d\xi.
\]
The phase is smooth on $[-3,3]$, with $|\phi''|$ bounded below and
all needed derivatives bounded above. Increase its zeroth and first
derivative bounds, if necessary, to at least $9/2$ and three times
the second derivative bound. Let $\mu$ be the pushforward of Lebesgue
measure $dw$ on a measurable subset of the line under a measurable
graph satisfying
\[
 w=ax+bt,\quad |a|\le1,\quad
 \sup_{[-3,3]}|b-a\phi'|\le C_*,\quad |t|\le R,
 \qquad R\ge1.
\]
Then $|b|$ is bounded, and every square of side $\ell$ has
$\mu$-mass at most $C\ell$. Constants below are uniform within these
phase and graph bounds.
\begin{proposition}\label{prop:annulus}
For input frequencies in $[-1,1]$,
\[
 \|Vg\|_{L^{2p',\infty}(\mu)}\lesssim_p
 R^{1/2-1/p}\|g\|_p\quad(2\le p<3),
 \qquad
 \|Vg\|_{L^{q,\infty}(\mu)}\lesssim_q R^{1/6}\|g\|_3
 \quad(3<q<\infty).
\]
\end{proposition}

\subsection{The external broad estimate and its local form}
We use \cite[Proposition 2.2]{CFJLZ} in the following form. Given
$\epsilon_1,\zeta>0$, $\zeta<1/100$, there is $b_*>0$ such that
on a square of side $K^2$, $K\ge2$, a function $G$ supported in
frequency in $[-9/8,9/8]$ satisfies
\begin{equation}\label{eq:broad}
 \|VG\|_{L^3(F,d\mu)}\lesssim K^{\epsilon_1}\|G\|_2
\end{equation}
where $F$ is the set on which
$|VP_IG|\le |I|^\zeta|VG|$ for all dyadic
$I\subset[-2,2)$ with $K^{-100}\le|I|\le K^{-b_*}$.
Here $P_I=\one_I(D)$. To obtain this form from the cited smooth tests,
normalize the square-growth constant, translate its time center by
a unitary multiplier, choose its loss parameter below $2\epsilon_1$
and its broadness exponent below $\zeta/2$, then reduce $b_*$.
An interval decomposition of a smooth test uses at most two maximal
dyadic intervals at each length. Its derivative has bounded $L^1$
norm. The omitted lengths below $K^{-100}$ contribute at most
$CK^{-50}\|G\|_2$ by Cauchy--Schwarz. On
$|VG|\ge K^{-5}\|G\|_2$ this passes the original broadness test for
large $K$; the remaining set is controlled using $\mu(B)\lesssim K^2$.
Bounded $K$ is handled directly. This explains the precise dependence
of \eqref{eq:broad}; the broad estimate itself is external.

Two elementary estimates will be used repeatedly. The kernel of
$VV^*$ with smooth frequency cutoff, or with an additional interval
cutoff, is $O((1+|z-z'|)^{-1/2})$ by the second derivative test and
one integration by parts in the nonstationary region. Square growth
and Schur's test then give, for $m=\mu(E)$,
\begin{equation}\label{eq:local2}
 \|VG\|_{L^2(E,d\mu)}\lesssim m^{1/4}\|G\|_2.
\end{equation}
The row integral inside radius $m$ is $O(\sqrt m)$ by annuli and
outside is at most $m\cdot m^{-1/2}$.
If two frequency intervals are separated by a fixed $c>0$ and the
first has length at most $r\le1$, the tensor-product $TT^*$ kernel
gives
\begin{equation}\label{eq:bilinear2}
 \|VG_1VG_2\|_{L^2(d\mu)}\lesssim_c
 r^{1/4}\|G_1\|_2\|G_2\|_2.
\end{equation}
Indeed the product kernel is bounded, with $d=|z-z'|$, by
$C_cr[(1+rd)^{-2}(1+d)^{-1/2}+(1+d)^{-3}]$.
At least one of the two phase derivatives is bounded below by
$c'd$ on its interval, since their velocities are separated by
curvature. Integrate there by parts at its own interval scale and
use the second derivative bound on the other. Square growth gives
row integral $O_c(r^{1/2})$, proving \eqref{eq:bilinear2}.

For a fixed smooth cutoff $\chi$, supported in $[-9/8,9/8]$, we need
a version of \eqref{eq:broad} adapted to the output mass, not to the
entire graph. For $m$ large choose $K=m^4$, $\epsilon_1=\epsilon/8$
and $0<\zeta\le\epsilon/10000$. Then
\begin{equation}\label{eq:localbroad}
 \int_E|V\chi(D)g|d\mu\lesssim_\epsilon
 m^{2/3+\epsilon/2}\|g\|_2+
 \sum_{K^{-100}\le r\le K^{-b_*}}r^{-\zeta}
 \int_E\max_{|I|=r}|VP_I\chi(D)g|d\mu.
\end{equation}
All lengths in the sum are dyadic. Here is the needed localization
argument. Split squares of side $K^2$ into nine classes by their
coordinate indices modulo three. Within a class distinct squares
are separated by $K^2$. For $m_B=\mu(E\cap B)$ let $w_B$ represent
any test
$\int_{E\cap B}Va_z(D)f(z)\overline{h(z)}d\mu(z)$,
where $|h|\le1$ and $a_z$ is chosen from $\chi,\chi\one_I$.
Then $\|w_B\|_2\lesssim m_B$ and
$|\langle w_B,w_{B'}\rangle|\lesssim K^{-1}m_Bm_{B'}$.
Normalize $\|g\|_2=1$. Whenever a residual test exceeds $m_B/m$,
subtract its orthogonal projection onto $w_B$. Each subtraction
lowers the squared norm by at least $c m^{-2}$ and at least
$|c_B|m_B/m$, where $c_B$ is its coefficient. Thus finitely many
steps terminate, with $\sum|c_B|m_B\le m$.
Collect the subtracted pieces by square as $g_B$. The cross bounds
give $\sum_B\|g_B\|_2^2\lesssim1+K^{-1}m^2\lesssim1$.
At termination the own-square residual tests are at most $m_B/m$;
other squares contribute at most $CK^{-1}m_Bm$. Choosing maximizing
phases shows that the sum of the $L^1(E\cap B)$ errors for all tests
is $O(1)$. On points where $\chi(D)g_B$ passes the broad test apply
\eqref{eq:broad}; Hölder over squares uses
$\sum m_B^{4/3}\le m^{4/3}$. At other points one failed interval
bounds the value, with additional error at most $1+K^{100\zeta}$
times the just-controlled residual. These estimates prove
\eqref{eq:localbroad}, and preserve the actual local functions on
the broad points for the next argument.

\subsection{A gain for separated factors on arbitrary output sets}
Let $\chi_1,\chi_2$ be smooth cutoffs supported in $[-9/8,9/8]$ with $\operatorname{dist}(\operatorname{supp}\chi_1,\operatorname{supp}\chi_2)\ge c>0$. For a fixed separated cutoff pair there exists $\delta_0>0$ with
\begin{equation}\label{eq:massgain}
 \int_E|VG_1VG_2|d\mu\lesssim
 m^{1/2-\delta_0}\|g_1\|_2\|g_2\|_2,
 \qquad G_i=\chi_i(D)g_i.
\end{equation}
Small $m$ follows from the direct supremum bound. For large $m$
normalize both inputs and apply the preceding local construction to
the first factor, with $\epsilon=1/40$. On broad points its squared
integral is at most $CK^{2\epsilon_1}m^{1/3}$; pairing with
\eqref{eq:local2} gives $CK^{\epsilon_1}m^{5/12}$.
For the narrow points, \eqref{eq:bilinear2} and orthogonality of
frequency intervals give at each width $r$
\[
 \int_E\max_{|I|=r}|VP_IG_1VG_2|d\mu
 \le m^{1/2}\Big(\sum_{|I|=r}\|VP_IG_1VG_2\|_2^2\Big)^{1/2}
 \lesssim m^{1/2}r^{1/4}.
\]
Multiplying by $r^{-\zeta}$ and using $r\le K^{-b_*}$ gives a strict
power gain. The residual is $O(1+K^{100\zeta})$ since the other
factor is uniformly bounded. Taking $\zeta$ sufficiently small
proves \eqref{eq:massgain}. The constants depend on the positive separation, cutoff bounds and fixed phase and graph constants, not on the output set or input functions.

\subsection{The cubic output-mass estimate}
For each $0<\epsilon<1/20$,
\begin{equation}\label{eq:cubicmass}
 \int_E|V\chi(D)g|d\mu\lesssim_\epsilon
 m^{2/3+\epsilon}R^{1/6}\|g\|_3.
\end{equation}
First restrict both the input support and the spatial projection of
$E$ to intervals of length $C_{\rm loc}R$. Then $m\lesssim R$ and
$\|g\|_2\lesssim R^{1/6}\|g\|_3$. Let $\mathfrak C(M)$ be the
best constant for masses at most $M$, finite by a crude supremum
bound. In \eqref{eq:localbroad}, the first term is acceptable.
For a narrow width $r$, choose the maximizing $I$ at each output
point, let $\nu$ be its center, put
$h=2\max(r,m^{-1/4})$, $L_h=hR$, and $R'=h^2R$.
For large $m$, $h<1/2$ and $R'\gtrsim m^{1/2}$.
Partition additionally by the length-$L_h$ interval $H$ containing
$x+t\phi'(\nu)$; write the pieces $E_i$ with masses $m_i$.
Set $u_I=P_I\chi(D)g$ and $f_i=\one_{C_{\rm loc}H}u_I$.
A smooth cutoff $\psi_I$ of width $h$ equals one on $I$.
Outside that input interval the phase derivative after
$\xi=\nu+h\eta$ has magnitude at least half
$h|x+t\phi'(\nu)-y|$. Integrating by parts 21 times and applying
Cauchy--Schwarz gives on $E_i$
\[
 |Vu_I-V\psi_I(D)f_i|
 \lesssim h^{1/2}(1+R')^{-20}\|u_I\|_2.
\]
Change variables by
\[
 X=h(x+t\phi'(\nu)),\quad T=h^2t,\quad
 w'=h^2w=ahX+(b-a\phi'(\nu))T,
\]
with phase $h^{-2}[\phi(\nu+h\eta)-\phi(\nu)-h\eta\phi'(\nu)]$.
It remains in the same phase class; the graph conditions are preserved. Under $w\mapsto w'$ the measure is $d\mu=h^{-2}d\mu'$ and the rescaled mass is $m_i'=h^2m_i\le m/2$. The rescaled input $\widetilde f_i(y)=e^{-i\nu y/h}f_i(y/h)$ satisfies $\widehat{\widetilde f_i}(\eta)=h\widehat f_i(\nu+h\eta)$, so evolution is preserved in modulus and $\|\widetilde f_i\|_3=h^{1/3}\|f_i\|_3$. Also $(R')^{1/6}=h^{1/3}R^{1/6}$.
Writing $A_0=2/3+\epsilon$, induction bounds the contribution by
\[
 \mathfrak C(m/2)\,
 h^{-2+2A_0+1/3+1/3}m_i^{A_0}R^{1/6}\|f_i\|_3.
\]
The exponent of $h$ is $2\epsilon$.
For disjoint equal-width intervals and $2\le p<\infty$,
\begin{equation}\label{eq:freqsum}
 \sum_I\|P_IF\|_p^p\lesssim_p\|F\|_p^p.
\end{equation}
To check it, use slightly enlarged smooth cutoffs: bounded overlap
at $p=2$ and uniform kernel $L^1$ norms at $p=\infty$ interpolate
on the product measure. Apply then the uniform interval multiplier
bound to each piece. Bounded overlap of $C_{\rm loc}H$ gives
$\sum_i\|f_i\|_3^3\lesssim\|g\|_3^3$.
Since $3A_0/2\ge1$, Hölder in $i$ costs at most $m^{A_0}\|g\|_3$.
The localization errors total $O(m^{-9}R^{1/6}\|g\|_3)$.
The sum of the factors $r^{-\zeta}h^{2\epsilon}$ is small for large
$m$: widths above $m^{-1/4}$ give
$O_\epsilon(K^{-b_*(2\epsilon-\zeta)})$, while smaller widths give
$O(\log K\,K^{100\zeta}m^{-\epsilon/2})$.
Thus $\mathfrak C(m)\le C+\mathfrak C(m/2)/2$, closing the induction.

For unrestricted supports, partition $x$ into length-$R$ intervals
$Q$. The near input uses the preceding bound and Hölder over $Q$.
The far input kernel decays arbitrarily rapidly and contributes,
for each $Q$, at most
$CR^{2/3-M}\sum_{Q'}(1+\operatorname{dist}(Q,Q')/R)^{-M}
\|g\|_{L^3(Q')}$.
Use $m_Q\lesssim R^{1-A_0}m_Q^{A_0}$, then sequence Young and
Hölder, to sum this tail. This proves \eqref{eq:cubicmass} globally.
Together with $\|V\chi(D)g\|_\infty\lesssim R^{1/6}\|g\|_3$,
it gives the second assertion of Proposition~\ref{prop:annulus}.

\subsection{The crossing mixed edge}
Put $u=1/p$, $\sigma=1/2-u$, $A_0=(1+u)/2$, $2\le p<3$.
For separated factors, \eqref{eq:cubicmass} restricted to subsets
of $E$ gives
$\|VG_i\|_{L^2(E)}\lesssim_\epsilon
m^{1/6+\epsilon}R^{1/6}\|g_i\|_3$.
Interpolate the resulting bilinear mass exponent $1/3+2\epsilon$
with \eqref{eq:massgain}. If $u=(1-\theta)/2+\theta/3$,
the interpolated mass exponent is strictly less than $u$ after
choosing $\epsilon$ small; its $R$ exponent is $\theta/3=2\sigma$.
Cauchy--Schwarz for the minimum and the direct supremum bound yield
\begin{equation}\label{eq:minmass}
 \int_E\min(|VG_1|,|VG_2|)d\mu
 \lesssim R^\sigma\min(m,m^{A_0-\eta})
 (\|g_1\|_p+\|g_2\|_p),
\end{equation}
for some $\eta>0$ small enough that $A_0-\eta>1-u$.

Repeatedly halve $[-1,1)$. At level $j$ let intervals have length
$r_j=2^{1-j}$ and write $v_l=VP_{I_l}g$.
Let $M_j$ be the maximum absolute sum over one or two adjacent
intervals, and $D_j$ the maximum of $\min(|v_a|,|v_b|)$ for
$2\le b-a\le3$. Among four children of at most two adjacent parents,
all entries larger than $D_j$ are in one adjacent pair. Therefore
$M_{j-1}\le M_j+4D_j$.
Stop at the first $J$ with $r_J\le R^{-1/2}$.
For every relevant separated pair at level $j$, use the preceding
parabolic change with $h=2r_j$ and the center of its four-interval
cover. The rescaled pair is separated by at least $1/2$.
Partition $E$ by its maximizing pair. If $m_i$ is the corresponding
mass and $b_i$ the sum of the two input norms, then
$\sum b_i^p\lesssim\|g\|_p^p$ by \eqref{eq:freqsum}.
Apply \eqref{eq:minmass} after scaling and sum by Hölder. Since
$-2+2\sigma+2A_0+u=0$, the result is
\[
 \int_E D_jd\mu\lesssim R^\sigma m^{A_0}
 \min\{(h^2m)^{1-A_0},(h^2m)^{-\eta}\}\|g\|_p.
\]
Both sides form summable geometric series as $h$ varies.
At the terminal level $h^2R$ lies between one and four; smooth
frequency cutoff kernels are rapidly decreasing uniformly for
bounded time and the graph has bounded mass per unit spatial
interval. They give both $L^p$ and supremum estimates there.
Interpolate to $2p'$ and use \eqref{eq:freqsum} to get
$\int_E M_J\lesssim R^\sigma m^{A_0}\|g\|_p$.
Summing the telescoping inequality proves the first assertion of
Proposition~\ref{prop:annulus}.

For the fractional phase, subdivide the unit annulus into a fixed
number of small intervals avoiding zero, and make the same parabolic
change; curvature and derivative bounds are then uniform.
With $N=2^j$, $R=N^\alpha$, $X=Nx$ and scaled time $Rt$, a
linearization $A_jg=U_{T(x)}\chi_j(D/N)g$ satisfies
\begin{equation}\label{eq:physicalannulus}
 \begin{aligned}
 \|A_jg\|_{2p',\infty}&\lesssim
 N^{1/p-1/(2p')}R^{1/2-1/p}\|g\|_p &&(2\le p<3),\\
 \|A_jg\|_{q,\infty}&\lesssim_q
 N^{1/3-1/q}R^{1/6}\|g\|_3 &&(3<q<\infty).
 \end{aligned}
\end{equation}
All constants are independent of the measurable choice $|T|\le1$.
\section{Summation through the distribution of the selected time}\label{sec:time}
The same time selection must be used on all annuli. The next argument
exploits that fact rather than summing their norms separately.
\begin{lemma}\label{lem:deletion}
Let $E\subset\R$ have measure $L\in(0,\infty)$, let $T$ be measurable,
and let $a_j>0$ satisfy $a_{j+1}/a_j\ge\lambda_0>1$ for all $j$. Put $D_j=La_j$.
For $0<\delta<1/8$ there are subsets $S_j\subset E$ such that
\[
 \sum_j|S_j|\lesssim (1+\log(1/\delta))^2L,
\]
and, for every $x\in E\setminus S_j$,
\[
 |\{y\in E\setminus S_j:
 c\delta D_j\le|T(y)-T(x)|\le C\delta^{-1}D_j\}|
 \le\delta L.
\]
The constants may depend on the fixed geometric growth and on $c,C$.
\end{lemma}
\begin{proof}
Let $\nu=T_\#(\one_Edx)/L$, a probability measure, possibly atomic.
Use two nested dyadic grids on the time line, with origins at scale
$2^l$ equal to zero and $(-1)^l2^l/3$. The latter is nested since
successive origins differ by an integer multiple of the finer length.
For each $j$, choose a coarse length the least $2^l>6C\delta^{-1}D_j$
and a fine length the largest $2^k<c\delta D_j$.
For either grid delete $x$ if its coarse and fine cells $P,I$ satisfy
$\nu(P)\ge\delta$ and $\nu(I)\le\nu(P)/2$.

At a fixed time point the sequence
$\log_2\max(\nu(P_l),\delta/2)$ drops by total at most
$\log_2(2/\delta)$ from coarse to fine. Each deletion accounts for
at least one unit of this drop. A step between two consecutive
levels is covered by at most $C'(1+\log(1/\delta))$ selected
coarse-to-fine intervals, because the $D_j$ grow geometrically.
Thus the number of deleted indices at that point is
$O((1+\log(1/\delta))^2)$. Integrating with respect to $\nu$ proves
the total-mass bound.

At least one of the two coarse grids contains the entire interval
$[T(x)-C\delta^{-1}D_j,T(x)+C\delta^{-1}D_j]$ in the cell of $T(x)$:
the two boundary sets are separated by at least a third of the cell
length. If this cell has mass below $\delta$, the assertion follows.
Otherwise each surviving $y$ in it, as well as $x$, has a fine cell
of mass strictly greater than half the coarse mass. These fine cells
must coincide, since disjoint cells cannot both have that mass.
Their diameter is less than the lower permitted time difference,
so no such $y$ occurs.
\end{proof}

\begin{theorem}\label{thm:summation}
Fix $2<p<p_0<3$, $q=2p'$, and write $(u,v)=(1/p,1/q)$ as the strict
convex combination with coefficient $\theta$ of
$(u_0,v_0)=(1/2,1/4)$ and
$(u_1,v_1)=(1/p_0,1/(2p_0'))$.
Let $s=\theta s_0+(1-\theta)s_1$ and
$B_{i,j}=2^{j(s-s_i)}B_j$. Assume the same measurable time selection $T$ throughout the family, and $a_{j+1}/a_j\ge\lambda_0>1$. Suppose uniformly over all $j$ and measurable sets $E$ of positive finite measure,
\[
 \|B_{1,j}^*h\|_{p_0'}\lesssim |E|^{1-v_1}
 \quad(|h|\le\one_E)
\]
and the kernel of $B_{0,j}B_{0,j}^*$ is bounded, for $N=2^j$, by
\begin{equation}\label{eq:timekernel}
 C\left[
 \frac{\one_{\{ca_j|x-y|\le|T(x)-T(y)|\le Ca_j|x-y|\}}}
 {|x-y|^{1/2}}+
 \sqrt N(1+N|x-y|)^{-1-\rho}\right],\qquad \rho>0,
\end{equation}
with the kernel constants $c,C,\rho>0$ and preceding adjoint bound independent of $j$, $E$ and $T$ (within the stipulated phase and time selection class). Then
\begin{equation}\label{eq:adjointsum}
 \sum_j\|B_j^*h\|_{p'}^{p'}\lesssim |E|^{p'/q'}
 \quad(|h|\le\one_E).
\end{equation}
Consequently finite sums $\sum B_jg_j$ map $\ell^p(L^p)$ to weak
$L^q$. If in a neighborhood of $p$ the same operators have
$B_j=2^{-js}A_j$ with $A_j$ independent of $p$ and $s=b+c/p$,
the conclusion improves to $L^{q,p}$, and hence to strong $L^q$.
\end{theorem}
\begin{proof}
Put $L=|E|$. Decreasing rearrangement of $r^{-1/2}$ gives
$\|B_{0,j}^*h\|_2\lesssim L^{3/4}$; the remainder in
\eqref{eq:timekernel} is pointwise bounded by the same power kernel.
Interpolate this with the other endpoint for the same function;
the powers of $N$ cancel, yielding
$\|B_j^*h\|_{p'}\lesssim L^{1/q'}$.

Apply Lemma~\ref{lem:deletion} and put
$h_j=h\one_{E\setminus S_j}$.
For the first kernel term, the row integrals over
$|x-y|<\delta L$ and $|x-y|>L/\delta$ are $O(\sqrt{\delta L})$.
On the middle region, the permitted time differences lie between
$c\delta D_j$ and $C\delta^{-1}D_j$. Its surviving $y$-mass is at
most $\delta L$; decreasing rearrangement again bounds the row
integral by $C\sqrt{\delta L}$.
The remainder row integral is at most
$C\min(\sqrt N L,N^{-1/2})$.
Thus
\[
 L^{-3/4}\|B_{0,j}^*h_j\|_2\lesssim
 \delta^{1/4}+\min(NL,(NL)^{-1})^{1/4}.
\]
Interpolate with the other endpoint and bound the deleted part by
the earlier single-index estimate. For
$Z_j=L^{-1/q'}\|B_j^*h\|_{p'}$ this gives
\[
 Z_j\lesssim\delta^{\theta/4}
 +\min(NL,(NL)^{-1})^{\theta/4}
 +( |S_j|/L)^{1/q'},\qquad Z_j\lesssim1.
\]
For $0<\lambda\le1$ choose
$\delta=c_0\lambda^{4/\theta}$ to make the first term less than
$\lambda/3$. Only $O(1+\log(1/\lambda))$ indices have the second
term larger than $\lambda/3$. The deletion bound and Markov's
inequality give
\[
 \#\{j:Z_j>\lambda\}\lesssim
 \lambda^{-q'}(1+\log(1/\lambda))^2.
\]
Since $p'>q'$, integration of this distribution function against
$p'\lambda^{p'-1}d\lambda$ is finite. This proves
\eqref{eq:adjointsum}. Hölder first in the input variable and then
in $j$ proves the restricted-dual weak estimate.

For strong type define the fixed operator
$\mathcal AG=\sum_j2^{-jb}A_jG(j,\cdot)$ on the measure space
$d\mu(j,x)=2^{jc}dx$ with counting in $j$.
Taking $g_j=2^{jc/p}G(j,\cdot)$ identifies its input norm with
$L^p(\mu)$. Apply the weak estimates on both sides of $p$ and real
interpolation to obtain $L^{q,p}$. The fact that $q$ decreases with
$p$ does not affect this interpolation formula. Since $p<q$,
$L^{q,p}\subset L^q$.
\end{proof}

For $2<p<3$, $q=2p'$, set
$s=F=(3/2-\alpha)/p+(\alpha-1)/2$ and
$B_j=N^{-s}U_T\chi(D/N)$. The second endpoint is
\eqref{eq:physicalannulus}; at the quadratic endpoint $s_0=1/4$,
the $TT^*$ kernel is
\[
 \frac{\sqrt N}{2\pi}\int
 e^{i[N(x-y)\xi+N^\alpha(T(x)-T(y))|\xi|^\alpha]}
 |\chi(\xi)|^2d\xi.
\]
Stationarity is possible only if
$|T(x)-T(y)|\asymp N^{1-\alpha}|x-y|$; there the second derivative
test gives $C|x-y|^{-1/2}$. Else repeated integration by parts gives
the second term of \eqref{eq:timekernel}. Take $a_j=N^{1-\alpha}$.
Theorem~\ref{thm:summation} and Littlewood--Paley, using $p\ge2$,
give
\begin{equation}\label{eq:crossing}
 \Big\|\sum_j U_TP_jf\Big\|_{q,p}
 \lesssim\Big(\sum_j2^{jsp}\|P_jf\|_p^p\Big)^{1/p}
 \lesssim\|J^sf\|_p.
\end{equation}
The low-frequency kernel is bounded and integrable uniformly in time.
The same proof applies to the phase
$|\xi|^\alpha+c|\xi|^\beta$, $0<\beta<\alpha<1$, for each fixed
real $c$: sufficiently high annuli retain uniform nonzero first and
second derivatives after normalization, and the lower frequencies
have integrable maximal kernel after summing the $O(|\xi|^\beta)$
remainder at zero. The constants are not uniform if the coefficient
of the leading power is allowed to vanish.

\section{The other mixed regions and local conclusions}\label{sec:mixedproof}
The differences between the candidate exponents are
$P-D=\alpha(v-u/2)$, $F-D=\alpha(1/2-u)$ and
$P-F=\alpha(u/2+v-1/2)$.
The diagonal boundaries are the prior theorem stated in Section~1.
We explain the remaining boundary and interpolation steps.

For $1<p<2$, $q=2p$, $s=u/2$, let $A_j=U_TP_j$.
At the endpoints
\[
 (p_0,s_0,v_0)=(1,1/2,1/2),\qquad
 (p_1,s_1,v_1)=(2,1/4,1/4),
\]
we have, for $|h|\le\one_E$,
\begin{equation}\label{eq:otheredge}
 \Big\|\sup_j2^{-js_i}|A_j^*h|\Big\|_{p_i'}
 \lesssim |E|^{1-v_i}.
\end{equation}
At $i=0$ the annular kernel bound
$N^{-1/2}|K_{j,t}(x)|\lesssim|x|^{-1/2}$ proves this by integration
over $E$. At $i=1$, the full $TT^*$ kernel of $U_TJ^{-1/4}$ is
bounded by $C|x-y|^{-1/2}$ by Lemma~\ref{lem:kernels} with $s=1/2$.
Hardy--Littlewood--Sobolev gives $L^2\to L^4$; Plancherel and
bounded frequency overlap give a square-sum strengthening of
\eqref{eq:otheredge}.

For interpolation with changing smoothness, take a simple function $h$.
Divide its decreasing rearrangement into rank intervals of sizes $2^l$ and write
\[
 h=\sum_l a_lh_l,\quad |h_l|\le\one_{E_l},\quad |E_l|\le2^l,
 \qquad \|(a_l2^{l(1-v)})\|_{\ell^2}\lesssim\|h\|_{q'}.
\]
This follows by choosing $a_l=h^*(2^{l-1})$ and using
$\ell^{q'}\subset\ell^2$; equal-value sets can be divided by
nonatomicity. Put
\[
 X_{i,l}=|a_l|2^{l(v_i-v)}\sup_j2^{-js_i}|A_j^*h_l|,
 \qquad X_i=(\sum_lX_{i,l}^2)^{1/2}.
\]
Minkowski in $L^{p_i'/2}$ and \eqref{eq:otheredge} give
\[ \|X_i\|_{p_i'}\le(\sum_l\|X_{i,l}\|_{p_i'}^2)^{1/2}\lesssim\|(a_l2^{l(1-v)})\|_{\ell^2}\lesssim\|h\|_{q'}, \]
with the same supremum interpretation at $p_i'=\infty$. Here $|E_l|^{1-v_i}\le2^{l(1-v_i)}$ and $q'<2$.
Grouping by $m=j-l$ and using $s_i=v_i$, $s=v$, yields
\[
 \Big(\sum_j2^{-2js}|A_j^*h|^2\Big)^{1/2}
 \le\sum_m\min_i2^{m(v_i-v)}X_i
 \lesssim X_0^{1-\theta}X_1^\theta,
\]
where $u=(1-\theta)u_0+\theta u_1$.
The last sum splits where its two geometric terms cross; zero values
follow by a limit. Hölder in $x$, duality and the input square
function prove the full $D=P$ edge, including its quadratic endpoint.

In the moving region interpolate analytically, at fixed $p$, between
the known diagonal and either $q=2p$ or \eqref{eq:crossing}.
The order $P$ is affine in $v$; the imaginary Bessel powers have symbol $\langle\xi\rangle^{i\tau}$, of modulus one and with $|\xi\partial_\xi\langle\xi\rangle^{i\tau}|\le|\tau|$. The one-dimensional Mikhlin theorem gives $L^p$ norm growth $O_p(1+|\tau|)$, so the interpolation applies uniformly to finite time selections.
In the zero-time region, for $p=2$, $q\ge4$, the $TT^*$ kernel at
$2s=1-2/q$ is bounded by $C|x-y|^{-2/q}$ by
Lemma~\ref{lem:kernels}, giving the assertion by fractional integration.
For $1<p<2$ use first the Sobolev embedding into
$\widetilde p=\min(q/2,2)$, then the just-proved boundary or quadratic
estimate. Its smoothness cost is exactly $u-v$.

In the focusing region take finite $p>2$ and
$q>\max(p,2p')$, and choose $q_1$ strictly between these endpoints
and $q$. The annular edge for $p<3$, the cubic estimate for $p=3$,
or the known diagonal estimate for $p>3$, combined with the annular
supremum kernel bound, gives
$\|A_j\|_{p\to q_1}\lesssim N^{u-1/q_1}R^{1/2-u}$.
At $s=F$ put $b_j=2^{js}\|\widetilde P_jf\|_p$. Then
\[
 \|U_TP_jf\|_{q_1}\lesssim2^{j(v-1/q_1)}b_j,
 \qquad\|U_TP_jf\|_\infty\lesssim2^{jv}b_j.
\]
For the rearrangement at measure $2^{-k}$, split $j\le k$ and $j>k$,
using the supremum and $q_1$ estimates respectively. After multiplying
by $2^{-kv}$ one obtains convolution of $(b_j)$ with a two-sided
summable geometric sequence. Its $\ell^p$ bound is the $L^{q,p}$
norm; Littlewood--Paley controls the input because $p\ge2$.
This covers all finite interior exponent pairs, with the diagonal
cubic exception retained.

For $q<p$ locally, restrict $g=J^sf$ to a larger bounded interval.
If $q>3$ use its $q$-diagonal estimate; if $q\le3\le p$ use the
strict cubic estimate; if $q<p<3$ use the $p$-diagonal estimate.
On the far input the high annuli are nonstationary and decay to
arbitrary order; the low-frequency kernel is uniformly integrable.
Hölder on the bounded near interval proves the claimed local bounds.
Nonnegative logarithmic smoothness is allowed at finite interior
critical points by Mikhlin; strict power margins absorb every fixed
logarithm by summable negative-order annular kernels. For bounded
input in the local statement, first localize the weighted input
and use a finite exponent as above, placing the logarithm directly
in the far annular symbols.

Finite time selections yield the same bounds for finite maxima.
For Schwartz data, continuity in time passes to the actual supremum.
For finite $p$ in a strong diagonal range, density extends the map
$g\mapsto(U_tJ^{-s}g)_{|t|\le1}$ to $L^p(\R;C[-1,1])$.
Smooth dyadic low-pass convolutions converge almost everywhere in
this Banach-valued norm: approximate by finite smooth vector-valued
functions, and control the remainder by the scalar maximal function
of its norm. At each fixed time this representative agrees with the
distributional Fourier evolution by approximation. For $p\ge3$,
$s>\alpha/6$, localize the input to use a finite cubic strong bound;
the far part converges uniformly in time by its summable kernels.
Exhausting the line gives the asserted continuous-time representative,
including bounded input. This also establishes the pointwise
positive statements after arbitrary fixed logarithmic weights
within a strict power margin.

\section{Necessary tests and a real gliding-hump principle}\label{sec:tests}
On a fixed frequency annulus of size $N$, any of the weights under
consideration obeys
$\|J^sW(D)f\|_p\lesssim N^sW(N)\|f\|_p$ for all $1\le p\le\infty$.
Insert a slightly larger smooth cutoff and rescale; its normalized
symbol has uniform derivatives and hence uniform kernel $L^1$ norm.

Three tests force $s\ge D,P,F$. A width-$N^{-1}$ Schwartz packet
with frequencies in $[N,2N]$, at time zero, gives
$N^{D-s}\lesssim W(N)$. For the moving test fix $a\in(0,1/4)$,
put $R=aN^\alpha$, $h=R^{1/2}/N$, $v_N=\alpha N^{\alpha-1}$,
and take a modulated packet of width $h$ centered at $Y$.
On $Y-x\in[5av_N/4,7av_N/4]$ choose $t=(Y-x)/v_N$.
The linear phase vanishes and the quadratic error is bounded on a
sufficiently narrow fixed rescaled frequency support. Output has
size bounded below on length $cav_N$, and input norm is $O(h^u)$.
Thus $N^{P-s}\lesssim_a W(N)$.
For focusing take a nonnegative nonzero smooth $\psi$ in $(1,2)$ and
$\widehat f(\xi)=N^{-1}\psi(\xi/N)e^{-it_0|\xi|^\alpha}$,
$0<t_0<1$. With $\ell=N^{\alpha-1}$, stationary phase and tail
integration give
$|f(x)|\lesssim_M N^{-\alpha/2}(1+|x|/\ell)^{-M}$.
At $t_0$ it has size bounded below on $|x|<c/N$, forcing
$N^{F-s}\lesssim W(N)$.
All three tests occur in an arbitrarily prescribed local interval
after translation. They prove the strict lower bounds and the
necessity of nonnegative logarithmic powers at finite mixed critical
points. Real and imaginary parts transfer failure to real inputs
up to fixed constants.

For $q<p$, $q>3$, place $\asymp\ell^{-1}$ focusing packets in a
fixed interval with separation $C\ell$. Spatial tail sums give input
norm $O(N^{-\alpha/2})$ and output bounded below on total measure
$cN^{-\alpha}$ at time $t_0$. This forces
$N^{\alpha(1/2-1/q)-s}\lesssim W(N)$, including $p=\infty$.
For global $q<p$, arbitrarily many well-separated translates of a
fixed nonzero Schwartz function give input norm $O(n^{1/p})$ but
output weak norm at least $cn^{1/q}$ already at time zero. This
excludes every global bound, regardless of $s$ and fixed weights.

We shall use the following explicit passage to real divergence.
\begin{lemma}\label{lem:gliding}
Suppose for every $a\in(0,1/4)$, $B\ge1$ and $\eta>0$ there are
real Schwartz data of arbitrarily small prescribed input norms and
$L^2$ norm, and finitely many rational times in $(a,2a)$, whose
maximum modulus exceeds one on a set $E$ with
\[
 |I\cap E|\ge c|I|-\eta
 \quad\text{for every interval }I\subset[-B,B],
\]
where $c>0$ is fixed. Then there is one real function in all the
prescribed spaces and $L^2$ with infinite limsup along positive
rational times tending to zero, almost everywhere.
\end{lemma}
\begin{proof}
At step $k$ take $B=k$, $\eta=2^{-k}$, and $a_k\downarrow0$.
The preceding finite Schwartz sum is bounded uniformly over space
and the compact time interval. Choose an amplitude exceeding this
bound plus $2k$, then choose the new input so small that its first
$k$ prescribed norms and its $L^2$ norm after multiplication are
below $2^{-k}$. Also make, for each earlier time set $\mathcal T_i$,
$\sqrt{\#\mathcal T_i}$ times that $L^2$ norm at most $2^{-k}$.
The sum converges in all required spaces and in $L^2$.
Unitarity and the finite-time maximum bound show that its tail at
$\mathcal T_i$ has $L^2$ norm at most $2^{-i}$. Chebyshev and
Borel--Cantelli make those tails at most one for all large $i$
almost everywhere. The limsup of the favorable sets occupies at
least proportion $c$ in every bounded interval: apply the displayed
bound to the unions of all sufficiently late sets and then decrease
the unions. By the Lebesgue density theorem its complement has measure
zero. The large new amplitude then forces divergence on this limsup.
Use the common representative at countably many rational times;
distributional limits identify the input norms.
\end{proof}

For $1<p<3$, let $s_-=\alpha/(2p)$. Replicate the moving packets
above at spacing $d=4av_N$ over $[-B,B]$, and add their conjugates.
Since $h/d\asymp R^{-1/2}$, their real sum $P$ satisfies
\[
 \|P\|_\infty\lesssim1,\quad \|P\|_1\lesssim BR^{-1/2},\quad
 \|P\|_2\lesssim\sqrt B R^{-1/4},\quad
 \|J^sW(D)P\|_p\lesssim_{a,B}N^{s-s_-}W(N).
\]
In the middle subinterval with $Y_i-x\in[5d/16,7d/16]$, adjust the
moving time by at most $\pi N^{-\alpha}$ to set its carrier phase
to zero. The main real part exceeds a fixed positive constant.
Other positive packets and all conjugate packets are nonstationary:
the latter correspond to negative times, whose centers stay at
least $d/8-o(d)$ from the grid. Their phase derivatives separate by
$d/h\to\infty$, so integration by parts makes the total error vanish.
Compactness and continuity permit finitely many positive rational
times with the same lower bound. These subintervals occupy at least
$(|I|-2d)/8$ of every interval $I\subset[-B,B]$.
Lemma~\ref{lem:gliding} applies if $s<s_-$ or if $s=s_-$ and
$W(N)\to0$. This gives real divergence, and hence excludes every
local weak output exponent, in those ranges.
\section{Quantitative real divergence at the two endpoints}\label{sec:divergence}
The constructions follow the simultaneous recurrence and recursive
focusing mechanisms in \cite[Section 3.2]{CFJLZ}, with explicit
frequency growth so that the additional weights can be tracked.

\subsection{Simultaneous times at the first endpoint}
Take $s=\alpha/2$ and $W=L_2^\gamma L_3^\kappa\ge1$ eventually
nondecreasing, with $W(N)=o(\log\log N)$. Fix $a,B$ as in
Lemma~\ref{lem:gliding}. We construct real $F_N$ with
\begin{equation}\label{eq:firstdiv}
 \|J^sW(D)F_N\|_1+\|F_N\|_2^2\lesssim B+1,
 \qquad \max_{t\in\mathcal T_N}|U_tF_N|
 \gtrsim_a\frac{\log\log N}{W(N)}
\end{equation}
on a fixed positive proportion of every interval, up to error $o(1)$,
where $\#\mathcal T_N\le N^{\alpha/4}$ and all times are rational
in $(a,2a)$.

Put $\beta=\alpha/(1-\alpha)$, $h=N^{\alpha-1}$,
$m=\lfloor c_0\log N\rfloor$. Take independent $Z_n$, uniform on
$[-1/16,1/16]$, for $|hn|\le B+2$. Choose a real even smooth
$\chi$ equal to one on $[-1,1]$ and supported in $[-2,2]$.
For a large fixed $A$ and
$b=\tfrac14(\alpha a/(m+1))^{1/(1-\alpha)}$ define
\[
 \widehat\rho_N(\xi)=\chi(\xi/(AN))-\chi(\xi/(bN)),\qquad
 F_N=hJ^{-s}W(D)^{-1}\sum_n\rho_N(\cdot-h(n+Z_n)).
\]
The weighted $L^1$ bound is the sum of two approximate-identity kernel
bounds. If the number of points is $H$, their separation is bounded
below by a fixed multiple of $h$. On any annulus $M\gtrsim bN$,
a slightly larger smooth cutoff and its kernel
$CM(1+Mh|n-l|)^{-2}$ bound the squared Fourier exponential-sum
integral by $CMH$, since $Mh\to\infty$. Summing dyadically gives
$\|F_N\|_2^2\lesssim h^2H\sum_{M\lesssim AN}M^{1-\alpha}
\lesssim hH$, proving the first bound in \eqref{eq:firstdiv}.

For $x=h(n+y)$, $1/4\le y\le3/4$, let
$d=y-l-Z_{n+l}$, $|l|\le m$, and put
$u(t)=(1-\alpha)\alpha^\beta t^{1/(1-\alpha)}N^\alpha$.
The stationary calculation of Lemma~\ref{lem:kernels} gives
\begin{equation}\label{eq:randomphase}
 W(N)h[U_tJ^{-s}W(D)^{-1}\rho_N](hd)
 =\frac{e^{-i\pi/4}c_\alpha\sqrt t}{|d|}
   e^{iu(t)|d|^{-\beta}}(1+o(1)).
\end{equation}
The error is uniform for $t\in[a,2a]$ and these indices: the stationary
frequency lies in $[4bN,AN/2]$, where the cutoff equals one in a
fixed relative neighborhood; its large phase parameter is at least
$a(4bN)^\alpha\to\infty$. Also $W(M)/W(N)\to1$ uniformly over
these logarithmically separated annuli. Terms with
$m<|l|\le C_am$ have $|d|\asymp|l|$ for large $m$; the normalized contribution is bounded by $C_a\sum_{m<|l|\le C_am}|l|^{-1}=O_a(1)$ by integral comparison with $\log C_a$.
Beyond them there is no stationary point; summing the annular tails
$ChM^{1-s}\sum_{l\ge1}(1+Mhl)^{-2}$ is bounded as well.

Choose $H_0=\lfloor N^{\alpha/4}\rfloor$ values $u_j=u(t_j)$ from
rational $t_j\in(a,2a)$ such that
\[
 |ku_i+lu_j|\ge N^{\alpha/2}
 \quad(i\ne j,\ |k|,|l|\le m^4,\ (k,l)\ne(0,0)).
\]
For each $l\ne0$, the forbidden interval for $u_j$ has length at most $2N^{\alpha/2}/|l|$. Summing over fewer than $H_0$ previous indices and $O(m^8)$ pairs gives total length $O(H_0m^8N^{\alpha/2})=o_a(N^\alpha)$, while the available interval has length comparable to $N^\alpha$. For $l=0$, $k\ne0$, the quantity is $|ku_i|\asymp_a |k|N^\alpha\gg N^{\alpha/2}$; for $k=0$, $l\ne0$ it is likewise automatically large. A finite union of closed forbidden intervals leaves an open subset, and continuity and strict monotonicity of $u(t)$ on $(a,2a)$ allow a rational time there.
Choose a smooth $2\pi$-periodic $0\le\psi\le1$, supported where
$\cos z>3/4$, with mean $\mu_0>0$, and set
\[
 X_j=\prod_{|l|\le m}
 \psi(u_j|y-l-Z_{n+l}|^{-\beta}).
\]
For a single random displacement the derivative of
$|y-l-Z|^{-\beta}$ is monotone and has magnitude at least
$c(m+1)^{-\beta-1}$. Expand the one- and two-time tests in Fourier
series through frequency $m^4$; smoothness makes the remainder
$O(m^{-4})$. The chosen frequency gaps and the first derivative
integral bound make all other terms
$O(m^{\beta+1}N^{-\alpha/2})$. Independence of the displacements
therefore gives, uniformly in $n,y$,
\[
 \mathbb EX_j=(\mu_0+O(m^{-4}))^{2m+1},\quad
 \mathbb EX_iX_j=(\mu_0^2+O(m^{-4}))^{2m+1}\quad(i\ne j).
\]
Here each factor separately satisfies the indicated error bound.
Choose $c_0$ small so that $H_0\mu_0^{2m+1}\to\infty$.
Since $X_j^2\le X_j$, the second moment estimate shows
$\Pr(\sum_jX_j>0)=1-o(1)$ uniformly. Fubini selects displacements
for which the total unsuccessful length among these half-cells is
$o(1)$. At successful points, multiply \eqref{eq:randomphase} by
$e^{i\pi/4}$ and take real parts. The harmonic sum over $|l|\le m$
is at least $c\sqrt a\log m$, and the other terms cost
$O_a(1)+o(\log m)$. This proves the second bound of
\eqref{eq:firstdiv}. Half-cells occupy at least half the length of
any interval, apart from $2h$ of end loss and the total exceptional
length. Divide by half the growing lower bound and apply
Lemma~\ref{lem:gliding}. This proves the first part of
Theorem~\ref{thm:divergence} and its unweighted truncation lower bound.

\subsection{A fixed frequency table at the cubic endpoint}
Now $s=\alpha/6$ and $W=L_2^\gamma L_3^\kappa\ge1$ is eventually
nondecreasing with the series in Theorem~\ref{thm:divergence} divergent.
Fix $a,B,\eta$ and choose an integer
$D_0>\max(16/\alpha,8/(1-\alpha))$. Set
\[
 N_j=N_0^{D_0^j},\quad w_j=W(N_j),\quad c_j=w_j^{-2},\quad
 H_n=\sum_{j=1}^nc_j.
\]
Since $\log N_j=D_0^j\log N_0$, we have $L_2(N_j)=\log(e+D_0^j\log N_0+O(1))\asymp_{D_0,N_0} j$ for $j\ge2$, assuming $N_0\ge2$. Hence $w_j\asymp_{D_0,N_0,\gamma,\kappa}j^\gamma(\log j)^\kappa$. The initial $N_0$ will depend on $a,B,\eta,\alpha,W$, as does the fixed $D_0$, but neither depends on $n$. The divergent series in Theorem~\ref{thm:divergence} therefore gives $H_n\to\infty$. We construct real $S_n=\sum_{j\le n}c_jG_j$ with
\begin{equation}\label{eq:stopped}
 \begin{aligned}
 \|J^sW(D)S_n\|_2+\|J^sW(D)S_n\|_\infty&\lesssim1+\sqrt{H_n},\\
 \operatorname{Re}U_{T_n(x)}S_n(x)&\ge H_n/2\quad(x\in E_n),\\
 |[-B,B]\setminus E_n|&\le\eta,
 \end{aligned}
\end{equation}
with finite rational-valued $T_n\in(a,2a)$.

Choose a nonnegative smooth $\chi$, of integral one, supported in a
sufficiently small fixed interval $[-\delta,\delta]$.
At step $j$ abbreviate
\[
 N=N_j,\quad R=aN^\alpha,\quad \lambda=R^{1/3},\quad h=\lambda/N,
 \quad r=\lambda^2/N,\quad v=\alpha N^{\alpha-1}.
\]
Define
\[
 g_X(x)=e^{iN(x-X)}\int e^{i(x-X)\xi/h}\chi(\xi)d\xi.
\]
For an initial focus time $\sigma\in[a,2a]$ put $Y=X+v\sigma$.
After removal of the carrier phase, $U_{t-\sigma}g_X$ is
\[
 \int e^{i(b\xi+cP_\lambda(\xi))}\chi(\xi)d\xi,
 \quad b=(x+vt-Y)/h,\quad c=(t-\sigma)N^\alpha/\lambda^2,
\]
where
$P_\lambda(\xi)=\lambda^2[(1+\xi/\lambda)^\alpha-1-
\alpha\xi/\lambda]$ has uniformly bounded derivatives,
$P_\lambda=O(\xi^2)$ and $|P_\lambda''|\asymp1$.
The second derivative estimate bounds this integral by
$C(1+|c|)^{-1/2}$, and it is $O_M(|b|^{-M})$ when
$|b|\ge C(1+|c|)$. The same estimates hold after inserting the
normalized multiplier $J^sW(D)/(N^sw_j)$, whose amplitude derivatives
are uniformly bounded. In particular at $t=0$ or $-2a\le t\le-a$,
\begin{equation}\label{eq:packetdecay}
 |U_{t-\sigma}g_X(x)|\lesssim
 R^{-1/6}(1+|x+vt-Y|/r)^{-8},
\end{equation}
also with that normalized multiplier.
For $|x-X|\le r$ choose
\[
 t=\sigma-(x-X)/v+\Delta N^{-\alpha},\quad |\Delta|\le\pi,
 \qquad (1-1/\alpha)N(x-X)+\Delta\in2\pi\Z.
\]
Then $|b|\le\alpha\pi/\lambda$ and
$|c|\le1/\alpha+\pi/\lambda^2$, so taking $\delta$ small makes
the real part exceed $9/10$. This time differs from $\sigma$ by
at most $C_\alpha a/\lambda$.

Fix a terminal $n$ and let
$A=C_*a^{-1/6}\sqrt{(B+1)H_n/\eta}$.
Write $Z_j=J^sW(D)S_j$, starting with $Z_0=0$,
$E_0=[-B,B]$ and $T_0=3a/2$. Initially divide $E_0$ into intervals
of length at most $N_0^{-3}$. At each stage its retained parent
intervals have constant time $\sigma_i$. Discard a parent if
$|Z_{j-1}|>A$ throughout it. From each other parent trim $10av$
from each end, fill the remainder by successive intervals of length
$r$, and discard the final incomplete piece. Let $X_i$ be their
centers and let $E_j$ be their union. Define
\[
 F_j=\sum_iU_{-\sigma_i}g_{X_i},\qquad G_j=F_j+\overline{F_j}.
\]
The centers $Y_i=X_i+v\sigma_i$ remain in their own parents.
They are separated by at least $r$ inside one parent and by at least
$19av$ across parents. Summing \eqref{eq:packetdecay} consequently gives
\begin{equation}\label{eq:increment}
 |c_jJ^sW(D)G_j(x)|\lesssim
 a^{-1/6}w_j^{-1}(1+\operatorname{dist}(x,[-B,B]))^{-3}.
\end{equation}
Divide the new intervals further into cells of length at most $N^{-3}$,
with at most $C(B+1)N^3$ cells. Choose the favorable time at each
midpoint, then perturb it by less than $N^{-3}$ to a rational time;
this is the value of $T_j$ on that cell.

Within a selected interval, other packets in its parent have linear
phases separated by at least a constant times $\lambda$, with
quadratic parameter $O(1)$. Across parents the linear parameter is
$\gtrsim\lambda^2$ while the quadratic one is $O(\lambda)$.
Nonstationary estimates make their combined error $O(\lambda^{-4})$.
The conjugate terms are controlled by \eqref{eq:packetdecay} at
negative time and contribute $O(R^{-1/6})$.
There are at most $C_{a,B}N$ packets, and each has spatial and time
first derivatives bounded by $CN$ and $CN^\alpha$. The full stage
has derivatives $O_{a,B}(N^2)$, so replacing the exact favorable
point and time by the cell and its rational value costs $O(N^{-1})$.
The preceding weighted sum has time derivative
$O_{a,B}(N_{j-1}^2)$. Thus it is enough to arrange
\[
 C_{a,B,\alpha}N_{j-1}^2N_j^{-\alpha/3}\le c_j/8,
 \qquad C_\alpha a/\lambda+N_j^{-3}<a2^{-j-3},
\]
and to make the remaining single-stage errors below $1/8$.
Then the real increment at the selected times is at least $c_j/2$,
and all times stay in $(a,2a)$. A single sufficiently large $N_0$
ensures all these inequalities: $c_j^{-1}$ grows only polynomially
in $j$ and its logarithm, whereas $2/D_0<\alpha/3$.

Disjoint frequency annuli and \eqref{eq:increment} give
$\|Z_n\|_2^2\lesssim a^{-1/3}(B+1)H_n$.
Each partial sum is a smooth low-pass of $Z_n$, so
$\max_j|Z_j|\lesssim M_{\rm HL}Z_n$. The $L^2$ maximal estimate,
with $C_*$ sufficiently large, makes the total measure lost by
stopping less than $\eta/2$. Trimming and incomplete cells lose at
stage $j$ at most
$C(B+1)N_{j-1}^3(20av+r)\le2^{-j-1}\eta$.
Again one $N_0$ suffices because $3/D_0<1-\alpha$.

To control the supremum after stopping, Bernstein and
\eqref{eq:increment} give
$\|Z_{j-1}'\|_\infty\lesssim a^{-1/6}N_{j-1}$, independently of $n$.
If $|Z_{j-1}(x)|>A+1$, its distance from any unstopped parent is at
least $c_a/N_{j-1}$: such a parent has a point with value at most
$A$ and has length at most $N_{j-1}^{-3}$. Summing the tails of
\eqref{eq:packetdecay} at the separated centers gives
\[
 |Z_j(x)-Z_{j-1}(x)|\lesssim_a
 (1+c_a/(N_{j-1}r))^{-7}\le2^{-j}.
\]
All these requirements are compatible with the same frequency table.
At a fixed $x$, start from the last step where the preceding value
was at most $A+1$. Its next increment is bounded by
\eqref{eq:increment}, and all subsequent increments by the summable
tail above. Hence $\|Z_n\|_\infty\le A+C_a$.
Together with the accumulated real increments and the measure bounds,
this proves \eqref{eq:stopped}.

Divide by $H_n/3$ and apply Lemma~\ref{lem:gliding}, prescribing
both weighted norms and $L^2$. The resulting weighted input lies in
$L^2\cap L^\infty$, and thus in every $L^p$, $p\ge2$, by interpolation.
For $W=1$, the largest $n$ with $2N_n\le M$ is comparable to
$\log\log M$, giving the stated square-root lower growth.
For $W=L_2^{1/2}$ it gives at least
$c\sqrt{\log\log\log M}$, where $c>0$ depends on the fixed parameters of the table, not on $M$. The series still diverges for
$W=L_2^{1/2}L_3^{1/2}$, proving the remaining assertion of
Theorem~\ref{thm:divergence}. This argument does not decide arbitrary
positive powers of the first logarithm $L$ at the cubic endpoint.

The counterexamples also pass to smaller powers with any fixed log
weight by negative-order multiplier kernels. At $p=1,\infty$, the
multiplier $L(D)^{-\delta}$, $\delta>0$, is a finite positive-measure
convolution: use
\[
 [\log(e+\langle\xi\rangle)]^{-\delta}
 =\frac1{\Gamma(\delta)}\int_0^\infty
 v^{\delta-1}(e+\langle\xi\rangle)^{-v}dv,
\]
then a second Gamma integral, $(e+\langle\xi\rangle)^{-v}=\Gamma(v)^{-1}\int_0^\infty t^{v-1}e^{-et}e^{-t\sqrt{1+\xi^2}}\,dt$. Bochner subordination gives
\[ e^{-t\sqrt{1+\xi^2}}=\frac{t}{2\sqrt\pi}\int_0^\infty s^{-3/2}e^{-t^2/(4s)}e^{-s(1+\xi^2)}\,ds. \]
Thus the inverse Fourier transform is a positive mixture of Gaussian heat kernels. Tonelli at zero frequency shows that the final measure has finite total mass $L(0)^{-\delta}$. This justifies
endpoint passage to negative logarithmic smoothness without invoking
an invalid endpoint Mikhlin assertion. Combining this section,
Section~\ref{sec:tests}, the kernel endpoint tests and the positive
mixed bounds proves Theorems~\ref{thm:mixed} and \ref{thm:logs}.

\section{Short-time maximal differences}\label{sec:rates}
Let
\[
 \mathcal D_Tf=\sup_{|t|\le T}|U_tf-f|,
 \quad C(T)=\sup_{f\in\mathcal S\setminus\{0\}}
 \frac{\|\mathcal D_Tf\|_q}{\|J^sL(D)^\gamma f\|_p},
 \quad A=T^{-1/\alpha},\quad0<T\le1/2.
\]
\begin{theorem}\label{thm:rates}
For $1<p\le q<\infty$, if $s_*<s<D+\alpha$ with arbitrary fixed
$\gamma$, or $s=s_*$ with $(p,q)\ne(3,3)$ and $\gamma\ge0$, then
\[
 C(T)\asymp T^{(s-D)/\alpha}L(A)^{-\gamma}.
\]
At $s=D+\alpha$ it is
$C(T)\asymp T\max\{1,L(A)^{-\gamma}\}$, and for $s>D+\alpha$
it is $C(T)\asymp T$.
If $p=1$ or $q=\infty$, take $s=s_*$ and define $1/b=1-D$
(thus $b=q$ or $p'$). In the strong endpoint range,
\[
 C(T)\asymp
 \begin{cases}
 T^{(s_*-D)/\alpha}L(A)^{1/b-\gamma},&b<\infty,\quad\gamma>1/b,\\
 L(A)^{1-\gamma},&b=\infty,\quad\gamma>1.
 \end{cases}
\]
All lower bounds remain valid for positive times only.
\end{theorem}
\begin{proof}
On annuli $1\le N\lesssim A$, all fixed rescaled derivatives of
$e^{it|\xi|^\alpha}-1$ are $O(TN^\alpha)$. Young's inequality
for the time-envelope kernel gives
$CTN^{\alpha+D-s}L(N)^{-\gamma}$.
When $s<D+\alpha$ these sum geometrically to the claimed bound.
Lower frequencies sum directly.
On $N\gtrsim A$ rescale $X=Ax$ and $\tau=t/T$.
Use a unit-time estimate of order $s_0$ with $s_*<s_0<s$ if
$s>s_*$, and $s_0=s$ at an allowed critical point. The remaining
high-pass multiplier, after extraction of $A^{-s}L(A)^{-\gamma}$,
is
\[
 \langle\eta\rangle^{s_0}(A^{-2}+\eta^2)^{-s/2}
       (L(A\eta)/L(A))^{-\gamma},\qquad |\eta|\gtrsim1.
\]
It satisfies uniform Mikhlin bounds; at critical order this uses
$\gamma\ge0$. Scaling contributes $A^{D-s}L(A)^{-\gamma}$.
At $s=D+\alpha$ subtract the linear term $it|\xi|^\alpha$ below $A$.
The remainder has annular bound $CT^2N^\alpha L(N)^{-\gamma}$,
which sums geometrically. The linear term is $itJ^{-D}$ composed
with the low-pass multiplier
$|\xi|^\alpha\langle\xi\rangle^{-\alpha}L(\xi)^{-\gamma}$,
of norm at most $C\max(1,L(A)^{-\gamma})$ on $L^p$, $1<p<\infty$: near zero the factor $|\xi|^\alpha$ obeys $|\xi|\,|\partial_\xi|\xi|^\alpha|=\alpha|\xi|^\alpha$, and away from zero differentiating the smooth low-pass symbol gives the same Mikhlin bound for the symbol and its first scaled derivative.
Fractional integration, or the identity when $D=0$, proves the upper
bound at saturation. Above it the annuli sum directly to $CT$.
For lower bounds take a nonzero fixed annular $f_0(Ax)$ at time $T$;
scaling yields $cA^{D-s}L(A)^{-\gamma}$. A fixed unscaled annular
input divided by $T$ converges in $L^q$ to a nonzero generator output,
yielding the additional $cT$ lower bound.

For $b=\infty$, necessarily $(p,q)=(1,\infty)$ and $s_*=1$.
Absolute high-frequency integration gives the claimed upper bound.
For the lower bound average over time against a nonnegative smooth
probability on $[T/2,T]$. Its oscillatory transform decays rapidly
for $|\xi|/A$ large, while the real part of its difference from one
is nonpositive everywhere and below $-1/2$ for $|\xi|\ge CA$.
The kernel value at spatial zero gives the required logarithmic tail.

Suppose $b<\infty$ and put $\theta=(s_*-D)/\alpha$.
For high-pass frequencies $|\xi|\gtrsim A$, distances $z=|x|>C/A$
are nonstationary for $|t|\le T$. Their $L^b$ envelope contributes
at most $CA^{D-s_*}L(A)^{-\gamma}$.
For $z\le C/A$, if $s_*\ge1/2$ then $\theta=0$ and the kernel
envelope is $Cz^{-1/b}L(1/z)^{-\gamma}$.
If $s_*<1/2$, then
$\theta=(1/2-s_*)/(1-\alpha)>0$; stationary annuli satisfy
$N\lesssim(T/z)^{1/(1-\alpha)}$, giving
\[
 C[z^{s_*-1}+T^\theta z^{-1/b}]L(1/z)^{-\gamma}
 \lesssim T^\theta z^{-1/b}L(1/z)^{-\gamma}.
\]
The last comparison uses $s_*-1+1/b=\alpha\theta$.
The identity kernel obeys the same bound. Its $b$th power integrates
over $0<z<C/A$ to the logarithmic order in the statement; low
frequencies are smaller by the previous geometric estimate.

For necessity, apply a smooth high-pass $1-\chi(D/A)$ to the
weighted input; its $L^p$ norm is uniformly bounded. At these endpoint
pairs, a fixed-time or time-averaged convolution has norm at least
the $L^b$ norm of its kernel, by approximate identities or duality.
When $s_*\ge1/2$, use the time average above on $0<z<A^{-2}$.
The identity part has main term
$cz^{-1/b}L(1/z)^{-\gamma}$ by \eqref{eq:bessel}, and the removed
low-frequency and averaged oscillatory kernels are at most
$CA^{1-s_*}L(A)^{-\gamma}$, negligible there.
When $s_*<1/2$, use $t=T$ on the same region.
The stationary frequency
$N_*=(\alpha T/z)^{1/(1-\alpha)}$ is much larger than $A$ and its
phase parameter tends uniformly to infinity. The stationary
calculation yields main modulus comparable to
$T^\theta z^{-1/b}L(1/z)^{-\gamma}$.
The nonstationary high-pass remainder is
$O(A^{1-s_*}L(A)^{-\gamma})$, and the identity term has relative
size $O((Az)^{\alpha\theta})$. Integrating either main term uses
\[
 \int_0^{A^{-2}}L(1/z)^{-b\gamma}\frac{dz}{z}
 \asymp L(A)^{1-b\gamma},
\]
which proves the matching lower bound.
\end{proof}
In particular the two diagonal endpoints $p=q=1$ and $p=q=\infty$
have strong short-time order $\sqrt T\,L(T^{-1/\alpha})^{1-\gamma}$
when $s=\alpha/2$ and $\gamma>1$.

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, literature
examination, editing and LaTeX typesetting. The authors take full
responsibility for the content of this paper.

\end{document}